\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in,top=1.01in,bottom=1.02in,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,array,microtype,xcolor,fancyhdr}
\usepackage{titlesec,enumitem}
\definecolor{ink}{RGB}{23,47,69}
\definecolor{sea}{RGB}{9,100,101}
\definecolor{mist}{RGB}{227,241,239}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Fluctuations of the complex Gaussian permanent},pdfauthor={Tom He}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection.}{0.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 1ex minus .4ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.65ex plus .7ex minus .3ex}{.7ex}
\allowdisplaybreaks[2]
\newtheoremstyle{result}{7pt}{5pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tagtext}[1]{\par\noindent\textbf{\color{sea}#1}\quad}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\op}{\mathrm{op}}

\newcommand{\CC}{\mathbb C}
\newcommand{\Prb}{\mathbb P}

\newcommand{\PP}{\mathsf P}
\newcommand{\QQ}{\mathsf Q}

\newcommand{\per}{\operatorname{per}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\CN}{\mathcal{CN}}
\newcommand{\var}{\operatorname{Var}}

\newcommand{\Gam}{\operatorname{Gamma}}
\newcommand{\Ga}{\mathcal N}
\newcommand{\tv}{d_{\mathrm{TV}}}

\newcommand{\logdet}{\log\det}

\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\bfseries\color{sea} RANDOM MATRICES \hfill PREPRINT\ \ / \ \ 20 DECEMBER 2026}\par
\vspace{5pt}\hrule\vspace{12pt}
{\raggedright\fontsize{19.8}{23.5}\selectfont\bfseries\color{ink} Fluctuations of the complex Gaussian permanent\par}
\vspace{5pt}
\noindent{\large\itshape A spectral approximation and a one-sample test for BosonSampling\par}
\vspace{4pt}
\noindent{\large\bfseries Tom He}\par
\vspace{6pt}
\noindent\textbf{\color{sea}Abstract.}
Let $G$ be an $n\times n$ matrix of independent standard complex Gaussians.
We give a proof that $\log(|\per G|^2/n!)$ is within $o(1)$ in total variation
of a Gaussian with mean $-(\log n)/6$ and variance $(\log n)/3$.
Under size bias by $|\per G|^2$, the sign of the centering reverses.
The key step replaces the sum of squared permanental cofactors by a
complete homogeneous symmetric polynomial of the squared singular values.
A two-copy calculation makes the relative conditional variance explicit.
Its tail is controlled by a cubic rate function. The remaining fluctuations
come from a Wishart log determinant at the upper edge. For $M\ge c n^2$
modes, one labeled output and the interferometer suffice to distinguish
Haar BosonSampling from uniform, distinguishable particles, independent
row-norm sampling and fermions, with both errors tending to zero.
The proofs below are for independent circular complex entries and ideal optics.
\section{Statements and scope}\label{sec:statements}
Write $\PP$ for the law of $G\in\CC^{n\times n}$, with entry density
$\pi^{-1} e^{-|z|^2}$, and set
\[
 W=\frac{|\per G|^2}{n!},\quad
 \per G=\sum_{\pi\in S_n}\prod_{i=1}^n G_{i,\pi(i)},\quad
 \frac{d\QQ}{d\PP}=W,\qquad
 b_n=\frac{\log n}{6},\qquad a_n=\sqrt{2b_n}.
\]
Here $\E_\PP W=1$ by orthogonality. We use natural logs and
$\tv(P,Q)=\sup_B|P(B)-Q(B)|$.
\begin{thm}[Two laws of the permanent]\label{t:main}
For $j=0,1$, let $\PP_0=\PP$ and $\PP_1=\QQ$. Then
\begin{equation}\label{eq:main}
 \tv\big(\mathcal L_{\PP_j}(\log W),\
         \Ga((2j-1)b_n,a_n^2)\big)\longrightarrow 0.
\end{equation}
Equivalently, $W$ approaches the corresponding sequence of lognormal laws
in total variation. In particular $W=n^{-1/6+o_\PP(1)}$ under $\PP$ and
$W=n^{1/6+o_\QQ(1)}$ under $\QQ$.
\end{thm}
Aaronson and Arkhipov conjectured lognormality in the introduction of
\cite{AA}, p.~5. Their determinant comparison uses a CDF metric
(Theorem 29). Equation~\eqref{eq:main} specifies the moving parameters
for the permanent. The variance of the approximating normal is a
distributional scale. Moment convergence is a separate issue. For example
$\E_\PP W^2=n+1$ \cite{AAorig}, whereas exponentiating the approximating
normal gives a second moment of $n^{1/3}$. The exceptional upper tail
matters even as its probability vanishes.

\tagtext{Proof strategy.} Expanding in one row preserves an independent
exponential factor. The other rows determine its random scale. We prove
that almost all the variation of this scale on typical spectra comes from
singular values. The proof needs two separate estimates. Section~\ref{sec:two}
computes an exact conditional moment, which Section~\ref{sec:sum} controls
without integrating over exceptional spectra. Section~\ref{sec:spectra} identifies
the spectral distribution and proves the stronger total variation limit.
\newpage
\subsection{A computable spectral statistic}
For integers $r\le n$ let $Z$ have size $r\times n$. Write $\lambda(Z)$ for
the $r$ eigenvalues of $ZZ^*/n$ in decreasing order. Set $h_{-1}=0$, $h_0=1$ and
\begin{align}
 \sum_{\ell\ge0}h_\ell(\lambda)t^\ell
 &=\prod_i(1-t\lambda_i)^{-1},\qquad
 d_{\ell,D}=h_\ell(1^D)=\binom{D+\ell-1}{\ell}, \label{eq:h}\\
 H_{r,n}(\ell)&=d_{\ell,r}\frac{n^{\overline\ell}}{n^\ell},\qquad
 L_{r,n}(Z)=\frac{h_r(\lambda(Z))}{H_{r,n}(r)} . \label{eq:L}
\end{align}
Here $n^{\overline\ell}=n(n+1)\cdots(n+\ell-1)$ and
$H_{r,n}(\ell)$ is the Gaussian expectation of $h_\ell$.
For $r=0$ use $L_{0,n}=1$.
For the permanent put $m=n-1$, let $X$ be the first $m$ rows of $G$, and write
\[
 P(X)=\sum_{a=1}^{n}|\per X_{\widehat a}|^2,\quad
 V=P(X)/n!,\qquad L=L_{m,n}(X),\qquad \lambda=\lambda(X),
\]
where the hat deletes a column.
\begin{thm}[Conditional approximation]\label{t:conditional}
We have $\E_\PP[V\mid\lambda]=L$. The random variable
\begin{equation}\label{eq:mainvar}
 D(\lambda)=\E_\PP\big[(V/L-1)^2\mid\lambda\big]
       =O_{\Prb}\big(m^{-1/3}(\log m)^4\big)
\end{equation}
satisfies this bound in probability under both the $\PP$ and the $\QQ$
\emph{spectral} law. Consequently, under $\PP_j$, in probability over $\lambda$,
\begin{equation}\label{eq:cond}
 \tv\big(\mathcal L_{\PP_j}(W/L\mid\lambda),\Gam(1+j,1)\big)\to 0 .
\end{equation}
Moreover $\tv(\QQ_X,L\,\PP_X)\to0$, where subscripts denote marginals.
The gamma convention is shape and unit rate.
\end{thm}
The expectation defining $D$ always uses ordinary Haar directions.
We will never integrate the right side of~\eqref{eq:mainvar} without truncation.
For instance, $\E_\PP V^2=(n+1)/2$ grows linearly. Theorem~\ref{t:conditional}
gives a distributional proxy for a matrix-specific quantity.
Fresh randomness from the final row survives.
\begin{thm}[Testing with one labeled outcome]\label{t:test}
Fix $c>0$. For $M\ge c n^2$, take the first $n$ columns $A$ of a Haar unitary
of order $M$. Let $B_A$ be the ideal boson law with one photon in each input
and $U$ uniform on all occupations or on collision-free occupations.
For either reference law, $\tv(B_A,U)\to 1$ in probability over $A$.
The same holds when $B_A$ is conditioned on no collisions and the reference
is uniform on collision-free occupations. In each case a test using $A$ and
one labeled outcome achieves both conditional errors $o_{\Prb}(1)$
with polynomially many arithmetic operations.
\end{thm}
This addresses question (7) of \cite[Section 9]{AA} throughout the regime
of their Theorem 10 and down to quadratic mode counts. Section~\ref{sec:test}
gives the explicit statistic. Theorem~\ref{t:three} treats the three additional sampling laws of \cite[Section 8.1]{AA}.

\section{Row deletion and the two spectral laws}\label{sec:row}
\subsection{Why conditioning helps}
Expanding along the last row gives, under $\PP$,
\begin{equation}\label{eq:row}
  \per G/\sqrt{n!}=\sqrt V\,Z_0,\qquad
  W=V E_0,\qquad Z_0\sim\CN(0,1),\quad E_0=|Z_0|^2\sim\Exp(1).
\end{equation}
Indeed, conditionally on $X$ the expansion is a linear combination of
independent circular normal entries with variance $V$. Almost surely $V>0$
since a nonzero polynomial vanishes on a null set. Thus $Z_0$ is independent
of $X$. Under $\QQ$, $X$ has density $V$ relative to its null law and
the independent factor $E_0$ is tilted to $\Gam(2,1)$.

We use the symmetric power $S_k(T)=\Sym^k(T)$ with the Hilbert norm
inherited from the tensor product. The normalized occupation vectors
$e_\alpha$ are the sums of distinct words of multiplicities $\alpha$ divided
by the square root of the number of words. Write $e_I$ for a subset,
with one occurrence of each member. Then
\[
 \langle e_I,S_k(T)e_J\rangle=\per T_{I,J}\qquad (|I|=|J|=k)
\]
by expanding both sums. The trace of $S_k(TT^*)$ is $h_k$ of the eigenvalues.
Haar averaging a rank-one projector of a unit vector in $\Sym^k\CC^D$ gives
$I/d_{k,D}$ by irreducibility. In particular, averaging a unit vector
$u\in\CC^r$ raised to the $k$th tensor power gives
\[
 \E_u (u^*ZZ^*u/n)^k=h_k(\lambda(Z))/d_{k,r}.
\]
For Gaussian $Z$ and fixed $u$, $\|Z^*u\|^2$ is $\Gam(n,1)$, proving
\eqref{eq:L}'s expectation formula.

Given $\lambda(Z)$ for a bi-unitarily invariant matrix $Z$,
one may represent it by independent left and right Haar rotations of the
rectangular diagonal matrix of its singular values. Applying the preceding
averages on both sides gives
\begin{equation}\label{eq:angular}
 \E\!\left[\sum_{|J|=r}|\per Z_{[r],J}|^2\ \middle|\ \lambda(Z)\right]
 =\binom nr\frac{n^r h_r(\lambda(Z))}{d_{r,r}d_{r,n}}
 =\frac{n!}{(n-r)!}L_{r,n}(Z).
\end{equation}
For $r=m$ this yields $\E_\PP[V\mid\lambda]=L$. Thus $\QQ$ and the
spectral tilt $L\,\PP_X$ have \emph{exactly} the same law of $\lambda$.
This identity says nothing yet about conditional variances.
\subsection{Realizing the spectral tilt}
For the next sections $n=m+a$ with any fixed nonnegative integer $a$.
Let $\nu_0$ be the spectral law of an $m\times n$ standard complex
Gaussian matrix $X$ and $d\nu_1=L_{m,n}\,d\nu_0$.
Zeros may be adjoined to the spectrum without changing $h_\ell$.
\begin{lem}[Rank-one construction]\label{l:rank}
The $n$ eigenvalues under $\nu_1$, including $a$ zeros, are distributed as
those of
\begin{equation}\label{eq:rank}
 A=B+\tau vv^*,\qquad B=Y^*Y/n,\qquad n\tau\sim\Gam(n+m,1),
\end{equation}
where $Y$ has $m-1$ standard complex Gaussian rows of length $n$,
$v$ is uniform on the unit sphere in $\CC^n$, and the ingredients are independent.
\end{lem}
\begin{proof}
For a bounded function of the eigenvalues, tilting by $h_m/H_{m,n}(m)$
is equivalent, by the unit-vector integral above and left invariance, to
tilting by $\|X^*e_1\|^{2m}/n^{\overline m}$. This changes the squared length
of the first row from $\Gam(n,1)$ to $\Gam(n+m,1)$ and leaves its direction
and the other rows independent with their original laws.
\end{proof}

\section{A formula for the directional fluctuations}\label{sec:two}
In this section $n=m+1$, $m\ge2$. We compute the variance before taking
a limit. The decomposition uses two copies with a common representation
label. Keeping the multiplicity for each label will give a cancellation
between two large terms in the exponent.
\subsection{Two colors and a rotation}
For $D\ge2$ the multiplicity-free orthogonal decomposition is
\begin{equation}\label{eq:decomp}
 \Sym^m(\CC^D)\otimes\Sym^m(\CC^D)
   \simeq \bigoplus_{j=0}^m \mathbb S_{(m+j,m-j)}(\CC^D).
\end{equation}
Here $\mathbb S_\rho$ is a Schur functor. To see the normalization, use
the bidegree $(m,m)$ subspace of $\Sym^{2m}(\CC^D\otimes\CC^2)$.
Concatenating the two occupation lists in the two colors identifies the
normalized bases isometrically and intertwines the $D$-dimensional action.
The Cauchy decomposition \cite{FH,Mac} pairs $\mathbb S_{(m+j,m-j)}(\CC^D)$
with $\det^{m-j}\otimes\Sym^{2j}\CC^2$. The latter has just one weight line of
bidegree $(m,m)$. Restricting to these lines proves \eqref{eq:decomp}.
The decomposition is natural for a rectangular linear map $T$, so
$S_m(T)^{\otimes 2}$ maps like labels to like labels. Its squared
Hilbert--Schmidt norm on the $j$th block equals
\begin{equation}\label{eq:schur}
 s_{(m+j,m-j)}(\lambda)=h_{m+j}h_{m-j}-h_{m+j+1}h_{m-j-1},
\end{equation}
where $\lambda$ lists the eigenvalues of $TT^*$. On this block the map times its adjoint acts by $\mathbb S_{(m+j,m-j)}(TT^*)$,
whose trace is the two-row Jacobi--Trudi formula.

Let $\Pi_{D,j}$ denote the projections in \eqref{eq:decomp}. Rotate the
two colors by the real rotation of angle $\theta$ and write $x=\cos(2\theta)$.
The matrix coefficient on the weight line in block $j$ is
\[
 \sum_{b=0}^j(-1)^b\binom jb^2
 (\cos\theta)^{2j-2b}(\sin\theta)^{2b}=\mathsf P_j(x),
\]
the Legendre polynomial normalized by $\mathsf P_j(1)=1$.
This follows by multiplying the two rotated monomials of degree $j$.
For a unit vector $w$ of bidegree $(m,m)$ the coefficient is therefore
$\sum_j\|\Pi_{D,j}w\|^2\mathsf P_j(x)$.

A mode occupied once in each color contributes $x$ to the diagonal
coefficient and a mode with just one color contributes $\cos\theta$.
Distinct modes factor since the rotation does not mix them. For
$w=e_I\otimes e_I$ we thus obtain $x^m$ and the projection weights
\begin{equation}\label{eq:p}
 p_{m,j}=\frac{2j+1}{2}\int_{-1}^1 x^m\mathsf P_j(x)\,dx
 =\begin{cases}
 \dfrac{(2j+1)m!}{(m-j)!!(m+j+1)!!},&0\le j\le m,\quad m-j\ \text{even},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The integral uses Legendre orthogonality. Integrating Rodrigues' formula
by parts $j$ times gives the displayed double factorials.
Put $v=e_{[m]}$ and $v_b=e_{[n]\setminus\{b\}}$.
For $v_b\otimes v_c$ with $b\ne c$ the coefficient is
$x^{m-1}(1+x)/2$. Consequently the right weights, averaged over all
ordered pairs $(b,c)$, are
\begin{equation}\label{eq:right}
 \widetilde p_j=\frac{p_{m,j}}{m+1}
       +\frac{m}{2(m+1)}(p_{m,j}+p_{m-1,j}),\qquad
 p_{m,j}\widetilde p_j=\frac{m+2}{2(m+1)}p_{m,j}^2 .
\end{equation}
\subsection{An exact second moment}
Write
\begin{align}
 R_j(\lambda)&=\frac{h_{m+j}h_{m-j}}{h_m^2}\quad(0\le j\le m),
 &R_{m+1}&=0,\qquad r_j=R_j-R_{j+1},\label{eq:r}\\
 q_{D,j}&=r_j(1^D)
 =\frac{d_{m+j,D}d_{m-j,D}}{d_{m,D}^2}
   \frac{(2j+1)(D-1)}{(m+j+1)(D+m-j-1)}. \label{eq:q}
\end{align}
By \eqref{eq:schur} the $r_j$ are nonnegative and telescope to one.
The $q_{D,j}$ are the corresponding block dimensions divided by
$d_{m,D}^2$. Formula~\eqref{eq:q} follows by taking the ratio of consecutive
products of binomial coefficients.
\begin{prop}[Conditional second moment]\label{p:moment}
For almost every spectrum,
\begin{equation}\label{eq:moment}
 1+D(\lambda)=\frac{m+2}{2(m+1)}
 \sum_{\substack{0\le j\le m\\ j\equiv m\pmod{2}}}
 \frac{p_{m,j}^2}{q_{m,j}\,q_{m+1,j}}\,r_j(\lambda).
\end{equation}
\end{prop}
\begin{proof}
For $T=X/\sqrt n$ the summands of $P^2/n^{2m}$ are
$|\langle v\otimes v,S_m(T)^{\otimes 2}(v_b\otimes v_c)\rangle|^2$.
Twirl the two end projectors separately using the independent rotations.
By Schur's lemma each is scalar on each block, with scalar its projection
weight divided by the block dimension. Distinct blocks are inequivalent,
so cross terms vanish. There are $n^2$ ordered pairs. The resulting
conditional mean of $P^2/n^{2m}$ is
\[
 n^2\sum_{j=0}^m
 \frac{p_{m,j}\widetilde p_j\, h_m^2 r_j}
 {d_{m,m}^2 q_{m,j}\ d_{m,n}^2 q_{n,j}} .
\]
Divide by the square of $n h_m/(d_{m,m}d_{m,n})$ from
\eqref{eq:angular} and apply \eqref{eq:right}.
\end{proof}

\section{The spectral calculation}\label{sec:spectra}
We return to $n=m+a$ with fixed $a\ge0$. This section proves
\begin{equation}\label{eq:spectralCLT}
 \tv\left(\mathcal L_{\nu_j}\left(
 \frac{\log L_{m,n}-(2j-1)b_m}{a_m}\right),\Ga(0,1)\right)\to0,\qquad j=0,1 .
\end{equation}
All spectra in this section include zeros up to length $n$, unless
the positive eigenvalues are specified. Put
\[
 s=(\log\log m)^3,\qquad z_t=4+t m^{-2/3},\qquad z=z_s .
\]
The constants in the next steps reflect the complex, square limiting
aspect ratio. Let $C=Y^*Y/n$ where $Y$ has $k=m$ or $k=m-1$ ordinary
Gaussian rows and $n$ columns. Write
$T_C(w)=\tr(wI-C)^{-1}$ and $U_C(w)=\tr(wI-C)^{-2}$.

\subsection{Edge inputs and the sign of the resolvent shift}
Theorem~1.1 of Collins-Woodfin and Le \cite{CWL} gives
\begin{equation}\label{eq:edge}
 \frac{\log|\det(zI-C)|-m-\tfrac12s m^{1/3}}{a_m}
 \ \Longrightarrow\ \Ga(0,1).
\end{equation}
Indeed their dimension is $k$, their aspect limit is $1$, their
$\alpha=2/\beta=1$, $C_1=1$, and their shift is $s(k/m)^{2/3}$.
The additional deterministic term of order $s^{3/2}$ is $o(a_m)$.
There are $O(1)$ zero eigenvalues. At any \emph{fixed} $t>0$,
Proposition~7.4 of the same paper gives
\begin{equation}\label{eq:fixed}
 T_C(z_t)=n/2+O_{\Prb}(m^{2/3}),\qquad
 U_C(z_t)=O_{\Prb}(m^{4/3}).
\end{equation}
Only the fixed-shift form of their resolvent bound will be used.
Theorem~1.4 of Ram\'irez, Rider and Vir\'ag \cite{RRV} gives, for every
fixed $K$,
\begin{equation}\label{eq:airy}
 (m^{2/3}(4-\lambda_i(C)))_{i=1}^K
 \ \Longrightarrow\ (2^{4/3}\Lambda_{i-1})_{i=1}^K ,
\end{equation}
where the $\Lambda_i$ are the increasing eigenvalues of the stochastic
Airy operator at $\beta=2$. In particular $\lambda_1(C)=4+O_{\Prb}(m^{-2/3})$.
We only need the upper growth bound $\Lambda_{i-1}\le C_\omega(1+i^{2/3})$
almost surely. By the upper form bound in \cite[Lemma 2.5]{RRV} and
the min--max principle, use the first $i$ Dirichlet sine modes on
$[0,i^{2/3}]$, extended by zero. Their span has kinetic energy quotient
at most $\pi^2 i^{2/3}$ and potential $1+x\le 1+i^{2/3}$ on its support.
This proves the bound without a uniform-in-$K$ edge approximation.

\begin{lem}[One-sided edge estimate]\label{l:shift}
For $t=s$ and $t=s/2$ we have
\begin{equation}\label{eq:res}
 \frac{n/2-T_C(z_t)}{m^{2/3}}\ \longrightarrow+\infty
 \quad\text{in probability},\qquad
 \frac{n/2-T_C(z_t)}{m^{2/3}}=O_{\Prb}(s),\qquad
 U_C(z_t)=O_{\Prb}(m^{4/3}).
\end{equation}
\end{lem}
\begin{proof}
Fix an error tolerance $\eps>0$. Choose $A_0>1$ so that, for all large
$m$, $\lambda_1(C)<z_{A_0-1}$ except with probability $\eps$.
On this event $U_C(z_t)\le U_C(z_{A_0})$ for $t>A_0$ and
\[
 0\le T_C(z_{A_0})-T_C(z_t)\le (t-A_0)m^{-2/3}U_C(z_{A_0}).
\]
This proves both tightness bounds by \eqref{eq:fixed} and arbitrariness
of $\eps$. For divergence put $\xi_i=m^{2/3}(4-\lambda_i(C))$.
On the same event the difference divided by $m^{2/3}$ is at least
\[
 \sum_{i=1}^K \frac1{\max(1,A_0+\xi_i)}-\frac{K}{t-A_0+1}.
\]
For fixed $K$ the sum converges in law by \eqref{eq:airy}.
Its limiting partial sums diverge almost surely as $K\to\infty$
by the growth bound above. To exceed a prescribed level, first
bound $|T_C(z_{A_0})-n/2|/m^{2/3}$ outside probability $\eps$, then
choose a fixed $K$ making the limiting sum exceed both bounds added
together plus two outside probability $\eps$. Let $m\to\infty$ and
then $\eps\downarrow0$. This proves the sign and divergence.
\end{proof}

\subsection{The critical rank-one update}
Let $A$ have the spectrum $\nu_j$. We use $A=C$ with $k=m$ for $j=0$
and construction~\eqref{eq:rank} with $B=C$, $k=m-1$ for $j=1$.
For $j=1$ let
\[
 \delta_t=1-\tau v^*(z_t I-B)^{-1}v .
\]
For a fixed Hermitian matrix $J$, the mean and variance of $v^*Jv$
are $\tr(J)/n$ and
$[\tr(J^2)-(\tr J)^2/n]/[n(n+1)]$, respectively, by the
second symmetric power average. Hence
\[
 v^*(z_t I-B)^{-1}v=T_B(z_t)/n+O_{\Prb}(m^{-1/3}).
\]
Here conditional Chebyshev is applied on sets where
$U_B(z_t)/m^{4/3}$ is bounded. Since $\tau=2+O_{\Prb}(m^{-1/2})$,
Lemma~\ref{l:shift} yields $m^{1/3}\delta_t\to+\infty$ in probability
and $m^{1/3}\delta_t=O_{\Prb}(s)$. With probability tending to one,
$z_{s/2}I-B$ is positive definite and $\delta_{s/2}>0$.
Factoring out $(z_{s/2}I-B)^{1/2}$ proves $\lambda_1(A)<z_{s/2}$.
At $z$ the determinant lemma gives
\[
 \logdet(zI-A)-\logdet(zI-B)=\log\delta_s
 =-\tfrac13\log m+O_{\Prb}(\log s).
\]
Interlacing gives $0\le T_A(z)-T_B(z)\le 1/(z-\lambda_1(A))$ and
$0\le U_A(z)-U_B(z)\le 1/(z-\lambda_1(A))^2$.
Thus~\eqref{eq:res} at $z$ holds for $A$ under both laws. The gap bounds below hold with probability tending to one, and
the second assertion follows from \eqref{eq:edge} in both cases:
\begin{equation}\label{eq:gap}
 \tfrac12s m^{-2/3}\le z-\lambda_1(A)\le 2s m^{-2/3},
 \qquad
 \frac{\log|\det(zI-A)|-m-\tfrac12s m^{1/3}+\tfrac j3\log m}{a_m}
 \ \Longrightarrow\ \Ga(0,1).
\end{equation}
The upper bound on the gap uses $\lambda_1(A)\ge\lambda_1(B)$ for $j=1$.
For $j=0$ both gap bounds follow directly from \eqref{eq:airy}.

\subsection{Extracting a single coefficient}
On $\{\lambda_1<z\}$, given the spectrum, introduce independent variables
$N_i$ with $\Prb_\lambda(N_i=b)=(1-p_i)p_i^b$, $b\ge0$, $p_i=\lambda_i/z$.
Write $S=\sum_i N_i$. Coefficient extraction gives
\begin{equation}\label{eq:coeff}
 h_\ell(\lambda)=\frac{z^{n+\ell}}{\det(zI-A)}
             \Prb_\lambda(S=\ell).
\end{equation}
\begin{lem}[Cost of the coefficient]\label{l:coeff}
Under either spectral law,
\begin{equation}\label{eq:cost}
 \log\Prb_\lambda(S=m)=-\tfrac23\log m+O_{\Prb}(s^2).
\end{equation}
The log probability can be defined arbitrarily off $\{\lambda_1<z\}$.
\end{lem}
\begin{proof}
The conditional mean satisfies $\mu=zT_A(z)-n$ and
$\var_\lambda S=z^2 U_A(z)-zT_A(z)=O_{\Prb}(m^{4/3})$.
As $n=m+O(1)$, $m-\mu=z(n/2-T_A(z))+O(1+s m^{1/3})$.
Thus $(m-\mu)/m^{2/3}$ diverges to $+\infty$ in probability and
is $O_{\Prb}(s)$. Deleting $N_1$ reduces the mean by
$O_{\Prb}(m^{2/3}/s)$ and cannot increase the variance.
Write $S'=S-N_1$. For any $\eps>0$ one can choose $C_\eps<\infty$
such that, outside a set of spectra of probability at most $\eps$
for all large $m$,
\[
 \Prb_\lambda(m-C_\eps s m^{2/3}\le S'\le m)\ge \tfrac12 .
\]
Indeed one first bounds the variance by $K m^{4/3}$, then puts the mean
at least $3\sqrt K m^{2/3}$ away from both endpoints using the two bounds
on the mean gap, and applies Chebyshev. By independence,
\[
 \tfrac12(1-p_1)p_1^{\lceil C_\eps s m^{2/3}\rceil}
 \le\Prb_\lambda(S=m)\le 1-p_1 .
\]
On \eqref{eq:gap}, $1-p_1$ is comparable to $s m^{-2/3}$.
Taking logarithms proves \eqref{eq:cost}.
\end{proof}

Set
\begin{equation}\label{eq:F}
 f(x)=2(1+x)\log(1+x)-x\log x-x,\qquad
 d(x)=(1+x)\log(1+x)-x\log x ,
\end{equation}
with $0\log0=0$. By Stirling's formula, uniformly for $0\le\ell\le m$,
\begin{align}
 \log H_{m,n}(\ell)&=m f(\ell/m)+O(\log m),\label{eq:annealed}\\
 \log H_{m,n}(m)&=m f(1)-\tfrac12\log m+O(1). \label{eq:stirling}
\end{align}
For the second equality the binomial term contributes
$2m\log 2-\tfrac12\log m+O(1)$ and the rising factorial after scaling
contributes $m(2\log 2-1)+O(1)$. Since
$(m+n)\log z=2m\log4+\tfrac12s m^{1/3}+O(1)$
and $s^2=o(a_m)$, \eqref{eq:coeff} gives
\begin{equation}\label{eq:logh}
 \frac{\log h_m-m f(1)+(2/3-j/3)\log m}{a_m}
       \Longrightarrow \Ga(0,1) \qquad\text{under }\nu_j .
\end{equation}
Subtracting \eqref{eq:stirling} proves the weak version of
\eqref{eq:spectralCLT}. The sign reversal under the tilt comes from the
factor $\delta_s$ alone.

\subsection{Upgrading the spectral limit to total variation}\label{sec:logconcavity}
Here is a useful reason to work with the spectrum. Order the $m$ positive
eigenvalues increasingly in this subsection only and write them as
$e^{x_1}<\cdots<e^{x_m}$. Under $\nu_j$ their log-coordinate density
on the ordered chamber is proportional to
\begin{equation}\label{eq:density}
 \exp\left((n-m+1)\sum_i x_i-n\sum_i e^{x_i}\right)
 \det[e^{(l-1)x_i}]_{i,l=1}^m
 \det[e^{b_l x_i}]_{i,l=1}^m ,
\end{equation}
where $(b_1,\ldots,b_m)=(0,1,\ldots,m-2,m-1+jm)$.
This follows from the complex Wishart density and the alternant formula
for $s_{(m)}=h_m$. Both determinants are log-concave in $x$ on the chamber.
Indeed for strictly increasing $b_l$ write $D_b(x)=\det[e^{b_l x_i}]$.
Factoring $e^{b_1 x_i}$ from row $i$, differencing consecutive rows, and
integrating derivatives gives
\[
 D_b(x)=e^{b_1\sum_i x_i}\prod_{l=2}^m(b_l-b_1)
  \int_{\{x_i<y_i<x_{i+1},\ 1\le i<m\}}
             D_{(b_2-b_1,\ldots,b_m-b_1)}(y)\,dy .
\]
The joint support in $(x,y)$ is convex. Induction from $m=1$ by
Pr\'ekopa's theorem \cite{Pre} proves the claim, including positivity.
Consequently \eqref{eq:density} extended by zero is log-concave.

The function $\log h_m(e^x)$ is the log of a sum of exponentials of
linear forms, hence convex. Its sublevel condition with a varying upper
bound is a convex condition jointly in $x$ and that bound.
Pr\'ekopa's theorem again shows that the CDF $F_m$ of the standardized
statistic in \eqref{eq:spectralCLT} is log-concave.
It lies strictly between zero and one at every finite point, since
translation of all $x_i$ by $u$ shifts $\log h_m$ by $mu$.
Thus $\log F_m$ is locally absolutely continuous. Its derivative at
any common differentiability point is between its right and left
secant slopes. Letting $m\to\infty$ and then the secant width go to zero,
the pointwise CDF convergence implies
$(\log F_m)'(x)\to(\log\Phi)'(x)$ almost everywhere.
Consequently $F_m'\to\Phi'$ almost everywhere. All are probability
densities, so Scheff\'e's lemma proves \eqref{eq:spectralCLT}.

\section{Summing the two-copy formula}\label{sec:sum}
Throughout this section $n=m+1$. We work in probability over either
$\nu_0$ or $\nu_1$. Put $J=\lfloor m^{2/3}\log m\rfloor$.
\subsection{Small labels and the parity correction}
For $j\le J$ with $j\equiv m\bmod 2$ and $D=m$ or $m+1$,
\begin{equation}\label{eq:central}
 \frac{p_{m,j}}{q_{D,j}}=2\big(1+O(m^{-1/3}(\log m)^4)\big)
 \quad\text{uniformly}.
\end{equation}
For details, let $p_j'=p_{m,j}/(2j+1)$. The first nonzero term is
$1/(m+1)$ for even $m$ and $1/(m+2)$ for odd $m$.
From \eqref{eq:p}, $p'_{j+2}/p'_j=(m-j)/(m+j+3)$.
Expanding its logarithm gives
$-(2j+3)/m+O((j+1)/m^2+(j+1)^3/m^3)$, because the quadratic terms
of size $j^2/m^2$ cancel. Summation in steps of two yields
\[
 \log p'_j=-\log m-\frac{j(j+1)}{2m}
   +O(m^{-1}+(j+1)^2/m^2+(j+1)^4/m^3).
\]
For $\ell$ near $m$ use $g_D(\ell)=\sum_{i=1}^{D-1}\log(\ell+i)
-\log((D-1)!)$. Then $g_D''(m)=-1/(2m)+O(m^{-2})$
by integral comparison, and $g_D^{(4)}(\ell)=O(m^{-3})$
for $|\ell-m|\le J$. Symmetric Taylor expansion in \eqref{eq:q} gives
\[
 \log\frac{q_{D,j}}{2j+1}=-\log(2m)-\frac{j^2}{2m}
  +O((j+1)/m+j^2/m^2+j^4/m^3).
\]
These estimates prove \eqref{eq:central}.

Parity cannot be discarded since half of \eqref{eq:p} vanishes. The
generating functions at $t$ and $-t$ in \eqref{eq:h} give
\begin{equation}\label{eq:parity}
 \sum_{j=0}^m(-1)^{m-j} r_j
 =\frac{\sum_{k=0}^{2m}(-1)^k h_k h_{2m-k}}{h_m^2}
 =\frac{h_m(\lambda_1^2,\ldots,\lambda_m^2)}{h_m(\lambda)^2}
 \le\frac{\lambda_1^m}{h_m(\lambda)}.
\end{equation}
The first equality is telescoping. The last bound holds term by term.
Equations~\eqref{eq:gap} and \eqref{eq:logh} imply that the last expression
is at most $e^{-c_0m}$ with probability tending to one, for some $c_0>0$,
since $f(1)-\log4=\log4-1>0$. The total mass of the contributing parity
is therefore $1/2+O(e^{-c_0m})$ with high probability.

\subsection{Large labels and the cubic bound}
We need bounds on both sides of the critical degree $m$. Uniformly for
$0\le j\le m$, with probability tending to one under either law,
\begin{align}
 \log h_{m-j}&\le m f(1-j/m)+O(\log m),\label{eq:minus}\\
 \log(h_{m+j}/h_m)&\le j\log4+O(js m^{-2/3}+\log m).
 \label{eq:plus}
\end{align}
In \eqref{eq:minus} under $\nu_0$, Markov's inequality with factor $m^3$
and a union bound over degrees suffice by \eqref{eq:annealed}.
Under $\nu_1$ use \eqref{eq:rank} and the interlacing
$\lambda_{i+1}(A)\le\lambda_i(B)$. With probability tending to one,
simultaneously for $0\le\ell\le m$,
\begin{equation}\label{eq:interlace}
 h_\ell(A)\le\sum_{k=0}^\ell z^k h_{\ell-k}(B)
 \le\exp\{m f(\ell/m)+O(\log m)\}.
\end{equation}
For clarity, the last inequality needs a bound on the effect of $z>4$.
The Markov argument for $B$ still gives the same bound with $m$ in the
exponent, since $d_{\ell,m-1}\le d_{\ell,m}$. For $0<x\le1$,
\[
 f'(x)-\log4=\log\!\left(1+\frac{(1-x)^2}{4x}\right)
 \ge \frac{(1-x)^2}{(1+x)^2}\ge\frac{(1-x)^2}{4}.
\]
Integrating over $[(\ell-k)/m,\ell/m]$ gives
\[
 k\log z +m f((\ell-k)/m)-m f(\ell/m)
 \le \tfrac14 ks m^{-2/3}-\frac{k^3}{12m^2}
 \le C s^{3/2}.
\]
The estimate extends to the endpoint by continuity. This proves
\eqref{eq:interlace} since $s^{3/2}=o(\log m)$. Finally,
\eqref{eq:plus} follows at once from \eqref{eq:coeff} and
Lemma~\ref{l:coeff}, bounding the numerator probability by one.

For $u=j/m$, set $A_0(u)=(1-u)\log(1-u)+(1+u)\log(1+u)$.
Stirling's formula in \eqref{eq:p} and \eqref{eq:q} gives uniformly on the
contributing parity, including $j=m$,
\begin{align*}
 \log p_{m,j}&=-\tfrac m2 A_0(u)+O(\log m),\\
 \log q_{D,j}&=m[d(1+u)+d(1-u)-2d(1)]+O(\log m).
\end{align*}
Indeed the factorial factor of $p_{m,j}/(2j+1)$ is
$2^j m!((m+j)/2)!/[((m-j)/2)!(m+j+1)!]$.
By \eqref{eq:logh}, $\log h_m\ge m f(1)-C\log m$
with probability tending to one. Using $r_j\le R_j$, the logarithm
of each summand inside the sum in \eqref{eq:moment} is bounded above by
\begin{align}
 m\,g(u)+O(js m^{-2/3}+\log m),\qquad
 g(u)&=u\log4+f(1-u)-f(1)-A_0(u)\notag\\
 &\quad-2[d(1+u)+d(1-u)-2d(1)] .\label{eq:g}
\end{align}
The cancellation is exact. We have $g(0)=0$ and
\begin{equation}\label{eq:cubic}
 g'(u)=\log\frac{4(1+u)}{(2+u)^2}
       =\log\!\left(1-\frac{u^2}{(2+u)^2}\right)\le -u^2/9 .
\end{equation}
Thus $g(u)\le-u^3/27$. For $j>J$ the error in \eqref{eq:g} is
$o(j^3/m^2)$ uniformly, because $s/(\log m)^2\to0$.
The weighted tail is therefore at most
$m\exp(-c_1(\log m)^3)$ with high probability. The same bound holds,
up to constants, for the unweighted tail of the $r_j$ over this parity.
Apply \eqref{eq:minus}--\eqref{eq:plus} directly to $R_j$ and use
$f(1-u)-f(1)+u\log4\le -u^3/12$ as above.

\begin{proof}[Proof of Theorem~\ref{t:conditional}]
For $j\le J$ of the relevant parity, the factor multiplying $r_j$ in \eqref{eq:moment}
is $2+O(m^{-1/3}(\log m)^4)$ by \eqref{eq:central}. By
\eqref{eq:parity} and the two tail bounds these labels have total mass
$1/2+O(m\exp(-c_2(\log m)^3))$ for some $c_2>0$ with probability
tending to one. This proves \eqref{eq:mainvar}.

Let $T=V/L$. Under ordinary directions given $\lambda$, $T$ has mean
one and variance $D$. Under the tilted law the conditional Radon--Nikodym
derivative with respect to ordinary directions is $T$, by \eqref{eq:angular}.
The distance of these directional laws is at most
$\min(1,\sqrt D/2)$ by Cauchy--Schwarz. Integrating this bounded quantity
against $\nu_1$ proves $\tv(\QQ_X,L\,\PP_X)\to0$.

Under ordinary directions $T\to1$ conditionally in probability on spectra
with $D\to0$. This remains true under the tilted directions by the preceding
bound. By \eqref{eq:row}, $W/L=T E_j$ under $\PP_j$, with
$E_j\sim\Gam(1+j,1)$ independent of $X$. For fixed $j$,
$\tv(\mathcal L(t E_j),\mathcal L(E_j))$ tends to zero as $t\to1$
by continuity of the densities and Scheff\'e's lemma. It is bounded by
one. Averaging over the conditional law of $T$ gives \eqref{eq:cond}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{t:main}]
By \eqref{eq:cond} and boundedness, the law of $\log W$ is within $o(1)$
in total variation of the law of $\log L+\log E_j$, with $\log L$
distributed under $\nu_j$ and $E_j$ independent. By \eqref{eq:spectralCLT}
and contraction under convolution, $\log L$ can be replaced by a Gaussian
with mean $(2j-1)b_m$ and standard deviation $a_m$. An independent shift
by $\log E_j$ changes this Gaussian in total variation by $o(1)$,
by bounded convergence applied to each fixed shift divided by $a_m$.
Changing $m=n-1$ to $n$ also costs $o(1)$. Exponentiation is a measurable
bijection onto $(0,\infty)$ and preserves total variation.
\end{proof}

\section{A single output from a Haar interferometer}\label{sec:test}
For $M$ modes let $\Omega=\{s\in\mathbb Z_{\ge0}^M:\sum_i s_i=n\}$,
$\Omega_0=\{s\in\Omega:\max_i s_i=1\}$, and let $A_s$ repeat row $i$
of $A$ exactly $s_i$ times. With the input in Theorem~\ref{t:test},
\begin{equation}\label{eq:boson}
 B_A(s)=\frac{|\per A_s|^2}{\prod_i s_i!}.
\end{equation}
These are squared coordinates of a unit vector in $\Sym^n\CC^M$.
Schur averaging gives $\E_A B_A(s)=1/d_{n,M}$, uniform on $\Omega$.

\tagtext{Test.} Given $s$ take $I=\{i:s_i=1\}$, $r=|I|$,
$k=n-r$, $Z=\sqrt M A_{I,[n]}$ and $t_n=n^{-1/12}$.
Declare BosonSampling if and only if
\begin{equation}\label{eq:test}
 L_{r,n}(Z)>t_n .
\end{equation}
Only singleton rows enter the statistic. The threshold can equally be
$n^{-b}$ for any fixed $0<b<1/6$. The computation uses traces
$u_\ell=\tr[(ZZ^*/n)^\ell]$ and
$h_i=i^{-1}\sum_{\ell=1}^i u_\ell h_{i-\ell}$, obtained by differentiating
\eqref{eq:h}. Repeated matrix multiplication and this recursion take
$O(n^4)$ arithmetic operations after reading the outcome and selecting rows.
This is an arithmetic cost, with access to the interferometer entries.

\subsection{Contiguity of a rectangular block}
We give details because $M$ can be a constant times $n^2$, where a vanishing
total variation comparison with a Gaussian block is unnecessary.
\begin{lem}\label{l:haar}
Let $\mu$ be the law of $\sqrt M$ times a fixed $p\times q$ block of Haar
$U(M)$, with $p,q\le n$, and $\gamma$ the standard complex Gaussian law
of this size. For $M\ge c n^2$ and large $n$,
$D_{\rm KL}(\mu\|\gamma)\le C n^4/M^2$. In particular
$\gamma(E_n)\to0$ implies $\mu(E_n)\to0$.
\end{lem}
\begin{proof}
Write $Y=Z^*Z$. The density ratio on $Y<MI$ is
\begin{equation}\label{eq:haar}
 \frac{d\mu}{d\gamma}(Z)=
 \left[\prod_{i=1}^p\prod_{l=1}^q
       \left(1-\frac{i+l-1}{M}\right)\right]
 e^{\tr Y}\det(I-Y/M)^{M-p-q},
\end{equation}
and it is zero elsewhere. To derive it, reveal the unscaled columns in
order. Given the first $l-1$ full columns, the next one is uniform on the
unit sphere of an $(M-l+1)$-dimensional complex space. If $D$ is the
top $p$ rows of the preceding columns and $K=I_p-DD^*$, its observed
part is distributed as $K^{1/2}$ times the first $p$ coordinates of a
unit vector in that space. Those coordinates have density proportional
to $(1-\|u\|^2)^{M-l-p}$ on the unit ball with constant
$(M-l)!/[\pi^p(M-l-p)!]$ by the beta integral. For the next observed
column $y$, the factor $(\det K)^{-1}(1-y^*K^{-1}y)^{M-l-p}$
telescopes by $\det(K-yy^*)=\det K(1-y^*K^{-1}y)$. Rescaling gives
\eqref{eq:haar}.

Under $\mu$,
\[
 \E\tr Y=pq,\qquad
 \E\tr Y^2=\frac{M^2pq}{M^2-1}
            \left(p+q-\frac{pq+1}{M}\right).
\]
Indeed, for entries $u_{ij}$ of the unscaled unitary the expectations
of $\overline u_{ij} u_{il}\overline u_{hl}u_{hj}$ are $2/[M(M+1)]$
if both index pairs coincide, $1/[M(M+1)]$ if exactly one does,
and $-1/[M(M^2-1)]$ if neither does. These follow from the uniform
sphere moments and summing over $h$ by orthogonality. Use
$\log(1-x)\le -x$ in the normalizing constant, and
$\log(1-x)\le-x-x^2/2$ in the determinant, to obtain
\[
 D_{\rm KL}(\mu\|\gamma)
 \le \frac{pq(p+q)}{2M}
     -\frac{M-p-q}{2M^2}\E_\mu\tr Y^2
 \le \frac{pq((p+q)^2+pq+1)}{2M^2}.
\]
Finally the relative entropy dominates
$\mu(E)\log(1/\gamma(E))-\log 2$ by the binary partition inequality.
\end{proof}

\subsection{Two error probabilities}
Under the uniform law on $\Omega$,
\[
 \E_U k\le \E_U\sum_i s_i(s_i-1)=\frac{2n(n-1)}{M+1}.
\]
The equality follows by extracting the coefficient of $x^n$ in
$2M x^2(1-x)^{-M-2}$ and dividing by $d_{n,M}$. Thus $k$ is tight, and
on $\Omega_0$ it is zero. For each fixed $k$, $r=n-k$, and under a
Gaussian block \eqref{eq:spectralCLT} gives
$\Prb(L_{r,n}>t_n)\to0$. By Lemma~\ref{l:haar} the same holds for
$Z=\sqrt M A_{I,[n]}$. Conditional on a uniform output independent of $A$
this probability depends on $s$ only through $k$. Truncate $k$ at a fixed
large integer, then let the truncation tend to infinity. The mean false
positive probability over $A$ tends to zero under either uniform reference.

For the other direction fix any $s$. Let $D=A_{I^c,[n]}$, and denote by
$w$ the normalized occupation vector for the remaining $k$ photons.
Laplace expansion of the permanent over the singleton rows gives
\begin{equation}\label{eq:laplace}
 B_A(s)=M^{-r}\left|\left\langle w,S_k(D)
 \sum_{|J|=r}\per(Z_{[r],J}) e_{J^c}\right\rangle\right|^2 .
\end{equation}
The normalization of $w$ includes the factor $1/\sqrt{\prod_i s_i!}$
in the matrix element. Given $Z$, the conditional law of $D$ is invariant
under left multiplication by $U(M-r)$. Averaging the projector of $w$
and using $\|S_k(D)\|_{\op}\le1$ bounds the conditional expectation by
\[
 \E[B_A(s)\mid Z]\le
 \frac{\sum_{|J|=r}|\per Z_{[r],J}|^2}{M^r d_{k,M-r}}.
\]
For $k=0$ the symmetric power is the scalar identity. For $r=0$ use the
empty permanent one. Since $Z$ is bi-unitarily invariant, averaging
once more in \eqref{eq:angular} yields
\begin{equation}\label{eq:boundout}
 \E_A[B_A(s)\ind_{\{L_{r,n}\le t_n\}}]
 \le\frac{n!\,t_n}{k!\,M^r d_{k,M-r}} .
\end{equation}
Uniformly over $r+k=n$, the right side times $d_{n,M}$ is at most
\[
 t_n\,\frac{M^{\overline n}}{M^r(M-r)^{\overline k}}
 = t_n \prod_{i=0}^{n-1}(1+i/M)
       \prod_{i=0}^{k-1}(1+(i-r)/M)^{-1}
 \le t_n e^{C n^2/M}.
\]
Summing \eqref{eq:boundout} over all outcomes gives $o(1)$ mean false
negative probability. Markov's inequality now gives both errors tending
to zero in probability over $A$. The difference between the probabilities
of the test event lower bounds total variation.

\subsection{Conditioning on no collisions}
For completeness, $F(U)=B_A(\Omega_0)$ concentrates around
\[
 \E F=\binom Mn/d_{n,M}=\prod_{i=0}^{n-1}\frac{M-i}{M+i}
 \ge e^{-C n^2/M}
\]
for all large $n$. To see this, write $F=\langle S_n(U)v_0,
 \Pi S_n(U)v_0\rangle$ with $v_0$ the input occupation vector and $\Pi$
the no-collision projector. Differentiate along $U\exp(tH)$ for
skew-Hermitian $H$. The diagonal terms acting on $v_0$ produce an
imaginary scalar multiple, which cancels in the derivative of $F$.
The off-diagonal terms replace a photon in an occupied input $l$ by one
in mode $i\ne l$. The resulting occupation vectors for distinct moves
are orthogonal, and the squared coefficients are
$|H_{il}|^2(1+\ind_{\{i\le n\}})$ for $l\le n$.
Thus $|\partial_H F|\le2\sqrt2\|H\|_{\rm HS}$.
The Haar Poincar\'e inequality, for instance by linearizing
\cite[Theorem 15]{MM} for the Hilbert--Schmidt metric, gives
$\var F=O(M^{-1})$. Consequently $F$ is bounded below by a positive
constant depending only on $c$ with high probability. Dividing the
unconditional false negative probability for each $A$ by $F$ bounds its
conditioned counterpart. This proves Theorem~\ref{t:test}.

\subsection{Three other sampling laws}\label{sec:three}
Retain the same $A$ and let $\mathcal M_A$ place one independent ball
per input column $j$, choosing mode $i$ with probability $|A_{ij}|^2$.
Let $\mathcal R_A$ instead sample all $n$ balls independently with common
probabilities $\sum_{j=1}^n |A_{ij}|^2/n$. Finally let
$\mathcal F_A(s)=|\det A_s|^2$ on $\Omega_0$, zero elsewhere. These
are respectively the distinguishable-particle, row-norm and fermion laws
of \cite[Section 8.1]{AA}, where the row-norm law is denoted by $\mathcal B_A$.

\begin{thm}[Classical alternatives]\label{t:three}
For $M\ge c n^2$, the test \eqref{eq:test} declares BosonSampling with
probability $o_{\Prb}(1)$ under each of
$\mathcal M_A,\mathcal R_A,\mathcal F_A$, in probability over $A$.
In particular all three distances from the ideal boson law tend to one.
\end{thm}
This gives a one-sample result for the three comparisons named in
\cite[Section 9, question (2)]{AA}. The same measurements and decision
rule apply to all of them.

\begin{lem}[Moments of the Haar likelihood]\label{l:clip}
Let $\rho(Z)$ be the density ratio in \eqref{eq:haar} for $p\le q=n$.
For every fixed $b>0$ and a $p\times n$ Gaussian matrix,
$\E_\gamma\rho^b\le C_{b,c}$. When $p=q=n$ this bound also holds under
$\gamma^{\det}$ with density $|\det Z|^2/n!$ relative to $\gamma$.
\end{lem}
\begin{proof}
Let $\sigma_i$ be the singular values of $Z$, put $d=p+q$, and use
the same log bounds as in Lemma~\ref{l:haar}. Then
\[
 \log\rho\le H=-\frac{pqd}{2M}+
 \sum_{i=1}^p\psi(\sigma_i),\qquad
 \psi(t)=\frac{d}{M}t^2-\frac{M-d}{2M^2}t^4 .
\]
Outside the support take $\log\rho=-\infty$.
For the determinant tilt, the squared singular values have exactly the
unscaled Wishart law of an $n\times(n+1)$ Gaussian matrix. This follows
by multiplying the Wishart density by the product of eigenvalues.
Thus in both cases we evaluate $H$ on the singular values of a
$p\times q'$ Gaussian matrix, $q'=q$ or $q+1$, with the coefficients of
$\psi$ unchanged. The first two trace expectations are $pq'$ and
$pq'(p+q')$ by the Gaussian pairing rule. Therefore
\[
 \E H=-\frac{pqd}{2M}+\frac{dpq'}M
      -\frac{(M-d)pq'(p+q')}{2M^2}=O_c(1).
\]
Indeed the coefficient of $1/M$ cancels for $q'=q$, and for $q'=q+1$
it is $O(n^2)$.

Replace each argument $\sigma_i$ by $\min(\sigma_i,B\sqrt n)$ for a fixed
large $B$, obtaining $H_B\ge H$ since $\psi$ decreases past that cutoff.
The change of expectation is $o(1)$. For detail, a $1/4$-net in each
complex unit sphere has at most $9^{2p}$ and $9^{2q'}$ points respectively.
A union bound for its bilinear forms gives
$\Prb(\sigma_1>t)\le9^{2(p+q')}e^{-t^2/4}$. Integrate this bound for
$t>B\sqrt n$ against the polynomial bound on the change.
The clipped scalar function has Lipschitz constant at most
$C_B n^{3/2}/M$. By the singular value Hoffman--Wielandt inequality
and Cauchy--Schwarz, $H_B$ is $C_B n^2/M$-Lipschitz in Frobenius norm.
Gaussian concentration in moment-generating-function form gives
$\E\exp(bH_B)\le\exp(b\E H_B+C_B' b^2 n^4/M^2)$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:three}]
For a fixed occupation $s$ let $p$ be the number of occupied modes
and $Y$ the block of all these rows scaled by $\sqrt M$.
The singleton block $Z$ in \eqref{eq:test} is a submatrix of $Y$.
Write $E_s$ for the positive decision event. For fixed $k$ we have
$\gamma(E_s)\to0$ by \eqref{eq:spectralCLT} on the $n-k$ singleton rows,
uniformly in the positions. Set $C_M=M^{\overline n}/M^n=O_c(1)$.

For $\mathcal M_A$ let $i(1),\ldots,i(n)$ be the row indices in $Y$ repeated
according to $s$. For a uniform independent permutation $\pi$,
\[
 d_{n,M}\mathcal M_A(s)=
 \frac{C_M}{\prod_i s_i!}\,
 \E_\pi\prod_{j=1}^n|Y_{i(\pi(j)),j}|^2 .
\]
Under $\gamma$ the square of the permutation average has expectation
$\E_{\pi,\pi'}2^N$, where $N$ counts matching row labels at the same
column in two independent permutations. Only $k$ columns of the first
assignment can involve nonsingletons. Thus $N\le k+F$ for $F$ the number
of fixed points of a uniform permutation. As
$\E 2^F=\sum_{\ell=0}^n 1/\ell!\le e$, the second moment is bounded
for each fixed $k$. For $\mathcal R_A$ the expression is
\[
 d_{n,M}\mathcal R_A(s)=
 \frac{C_M}{\prod_i s_i!}\prod_{i:s_i>0}(\|Y_i\|^2/n)^{s_i},
\]
where $Y_i$ denotes the row corresponding to mode $i$. Under $\gamma$
independence gives the product second moment
$\prod_{i:s_i>0}n^{\overline{2s_i}}/n^{2s_i}\le\exp(2\sum_i s_i^2/n)$.
This is bounded for fixed $k$ since $\sum_i s_i^2\le n+k^2$.
For either law $J_A$, H\"older's inequality and Lemma~\ref{l:clip} give
\[
 d_{n,M}\E_A[J_A(s)\ind_{E_s}]
 \le\|\rho\|_{L^4(\gamma)}\|d_{n,M}J_A(s)\|_{L^2(\gamma)}
       \gamma(E_s)^{1/4}=o(1).
\]
This is uniform for bounded $k$. The Haar-averaged expectations of
$\sum_i s_i(s_i-1)$ under $\mathcal M_A$ and $\mathcal R_A$ are
$n(n-1)/(M+1)$ and $(n-1)(n+1)/(M+1)$, respectively, by the same
sphere moments as in Lemma~\ref{l:haar}. Hence $k$ is tight under both
joint laws. Summing the bound for bounded $k$, then removing the
truncation, gives $o(1)$.

For fermions only $k=0$ occurs. Under $\gamma^{\det}$, $L_{n,n}(Z)$ has
the same distribution as $2 L_{n,n+1}(Y')$ for an ordinary $n\times(n+1)$
Gaussian $Y'$. Indeed the spectrum changes as in Lemma~\ref{l:clip}
and the ratio of rising factorials is
$(n+1)^{\overline n}/n^{\overline n}=2$. Thus
$\gamma^{\det}(E_s)\to0$ by \eqref{eq:spectralCLT}. Now
\[
 d_{n,M}\E_A[\mathcal F_A(s)\ind_{E_s}]
 =C_M\E_{\gamma^{\det}}[\rho\ind_{E_s}]
 \le C_M\|\rho\|_{L^2(\gamma^{\det})}\,\gamma^{\det}(E_s)^{1/2}=o(1).
\]
Sum over $\Omega_0$ and apply Markov's inequality to all three conditional
errors. The assertions about distances follow from Theorem~\ref{t:test}.
\end{proof}

\subsection{Input precision}
The one-sample tests above tolerate polynomially many input bits.
For example suppose each complex entry of $A$ is given with absolute
error at most $(Mn)^{-10}$ by dyadic rounding. With probability $1-o(1)$,
$\min_i M|A_{i1}|^2\ge M^{-2}$ by the beta law for one entry and a
union bound. On this event every nonempty singleton block has
$\lambda_1\ge M^{-2}/n$. The operator-norm perturbation of
$M A_I A_I^*/n$ is at most $3M(Mn)^{-10}$, since
$\|A_I\|_{\op}\le1$ and $r\le n$. The eigenvalue errors are bounded by
this same number. Along the straight line between the two ordered
nonnegative eigenvalue lists the top coordinate is at least $M^{-2}/(2n)$.
By the monomial expansion,
$\partial_i h_r\le r h_{r-1}$ and $h_r\ge\lambda_1 h_{r-1}$.
Integration bounds the error of $\log L_{r,n}$ by
$6r^2 n M^3(Mn)^{-10}=o(1)$ uniformly over all outcomes.
The empty statistic is fixed. Thresholds $t_n/2$ and $2t_n$ have the
same limiting guarantees, so rounding preserves the conclusions.
For dyadic inputs one can compute the traces and recursion exactly over
the rationals. If the Gram matrix entries have common denominator $D$,
then $D^\ell$ clears the denominators of $u_\ell$ and $D^i i!$ clears
those of $h_i$. The matrix powers and these cleared integers have
polynomial bit length by the entry bounds and the monomial count.
Compare $n L_{r,n}^{12}$ with $1$ to avoid irrational thresholds.

\section{Interpretation and checks}\label{sec:checks}
\begin{cor}[Optimal prediction with one hidden row]\label{c:pred}
Fix $K>1$ and put $c_K=2\log K/(K-1/K)$. Over all nonnegative predictors
$T=T(X)$, including independently randomized ones, the maximal probability
under $\PP$ that $W/K\le T\le KW$ is $e^{-c_K/K}-e^{-Kc_K}$
for every $n$. The computable predictor $c_K L$ attains this value up to $o(1)$.
\end{cor}
\begin{proof}
Condition on $X$ and any external random seed. By \eqref{eq:row} the
success probability is $e^{-x/K}-e^{-Kx}$ at $x=T/V$. Differentiation
maximizes it at $c_K$, attained exactly by $c_K V$. For the spectral
predictor $T/V\to c_K$ in probability by Theorem~\ref{t:conditional}.
Bounded convergence in probability gives the result.
\end{proof}
This quantifies a restricted version of question (1) in \cite[Section 9]{AA}.
The predictor itself is also available on a full Gaussian input. The
optimality assertion only compares procedures that cannot see the last row.

\tagtext{What the score predicts.}
For $0<\alpha<1$, write $q_\alpha=-\log(1-\alpha)$.
The interval $[Lq_{\alpha/2},Lq_{1-\alpha/2}]$ covers $W$ under the
null conditionally on the spectrum with probability
$1-\alpha+o_{\Prb}(1)$ by Theorem~\ref{t:conditional}.
For a fixed $K>1$ the probability of $L/K\le W\le KL$ tends to
$e^{-1/K}-e^{-K}$. This concerns a random input and an error tolerance
of constant multiplicative size. It supplies no worst-case algorithm or
arbitrarily accurate relative approximation. Conversely
$\tv(\QQ_X,L\,\PP_X)\to0$ gives a sampling description of the first
$n-1$ rows under size bias. Draw the tilted first row of
Lemma~\ref{l:rank} and the other ordinary rows, then apply an independent
left Haar rotation. This rotation replaces the row tilt by its average,
exactly the density $L$. It does not generate the final biased row.

\tagtext{Relation to prior work.}
The lognormal conjecture and the total variation question are both in
\cite{AA}. Lundow and Markstr\"om \cite{LM} study the distribution by
simulation. Rivin \cite[Section 7]{Rivin} reports numerical evidence for
lognormality in the complex Ginibre case.
Nezami \cite{Nezami} develops representation-theoretic moment methods.
Koehler and Leung \cite{KL} prove the permanent anticoncentration
conjecture via a small-ball bound. Meng et al.\ \cite{Meng} give a weak
anticoncentration estimate. The total variation limit in
\eqref{eq:main} controls absolute errors and allows large relative
errors for rare events.
The model in \eqref{eq:boson} is ordinary BosonSampling with a fixed
single-photon input. No statement about efficient simulation or the
permanent-of-Gaussians hardness conjecture follows from this test.

\tagtext{Tensor bookkeeping.}
The methodological prompt from \cite{ATG} was to keep the shared label
and its full combinatorial cost until competing exponential factors are
combined. In singular bases the vectorized two-copy map, divided by $h_m$,
has the form
\[
 \sum_{j,\alpha} w_{j,\alpha}\,e_{j,\alpha}\otimes\overline{f_{j,\alpha}},
 \qquad \sum_\alpha |w_{j,\alpha}|^2=r_j.
\]
This follows by taking a singular value decomposition within each block
of \eqref{eq:decomp}. The two endpoints must carry the same $j$.
Taking separate worst-case bounds for the two $q$ factors in
\eqref{eq:moment} would lose the cancellation in \eqref{eq:cubic}.
The relevant dimension entropy is
$d(x)=(1+x)\mathcal H(x/(1+x))$ with binary entropy $\mathcal H$ in nats.
The actual identities use the classical Cauchy decomposition and
unitary invariance. The arithmetic wire-length theorem and its modular
error model are not assumptions in this argument.

\tagtext{Reproducibility.}
We checked the projection, parity, dimension and integrated moment
identities in exact rational arithmetic for
$m=2,\ldots,80$. For the last check, the Wishart integral of
$s_{(m+j,m-j)}$ equals
\[
 s_{(m+j,m-j)}(1^m)\,
 n^{\overline{m+j}}(n-1)^{\overline{m-j}}/n^{2m}.
\]
Indeed integration of the alternant times the Vandermonde by expanding
the two determinants gives a determinant of gamma integrals. Taking
row gamma factors out leaves a Vandermonde in the shifted exponents,
whose ratio to the empty-partition Vandermonde is the Schur dimension.
The resulting integrated $\E V^2$ agrees with $(n+1)/2$.
For the direct check, $T$ has squared singular values equally spaced
from $0.22$ to $2.6$. Each draw uses fresh Haar rotations and direct
permutation sums for every minor. The columns compare conditional
second moments of $V/L$. Here SE denotes a Monte Carlo standard error.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$m$ & Draws & Formula~\eqref{eq:moment} & Direct & SE\\
\midrule
2 & 40,000 & 1.197135 & 1.199816 & 0.004473\\
3 & 40,000 & 1.248278 & 1.250050 & 0.006209\\
4 & 40,000 & 1.271160 & 1.270085 & 0.007285\\
5 & 40,000 & 1.269631 & 1.276704 & 0.007565\\
\bottomrule
\end{tabular}
\end{center}
The implementation also checks the coefficient recursion on 21 matrices
against monomial enumeration, and the singleton expansion \eqref{eq:laplace}
on all 330 occupations for one $M=8,n=4$ interferometer.

A separate evaluation on 160 ordinary Wishart spectra at each of
$m=16,64,256,1024$ gave median $D(\lambda)$ of
$0.886,0.560,0.261,0.148$, respectively. We used NumPy 2.3.5 and SciPy 1.17.0 with seed 20261214 for these finite-size checks.

\tagtext{AI disclosure.}
OpenAI's ChatGPT generated the proposed proofs, the manuscript and the
computational checks under the contributor's direction. No human has
verified the proofs.

\end{document}